\documentclass[11pt,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\R}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\body}{\mathcal{C}_E}
\newcommand{\dd}{\mathsf{d}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\KL}{KL}
\numberwithin{equation}{section}

\title{Gram flows of linkages, two sharp dimension thresholds and entropy}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
One matrix flow describes a pendulum in every ambient dimension. For a connected pinned linkage admitting a full rank state, the deficit $D$ of the log Gram determinant is conserved. With $N$ moving joints in dimension $k$, the motion concentrates about the maximizing rotation uniformly in time if and only if $N^2/k\to0$. Throughout this regime $kD$ has a chi-square approximation in total variation, uniformly over graphs, lengths, masses, fields and admissible energies. As $N$ grows, the normalized matrix fluctuation approaches a standard Gaussian in total variation precisely when $N^3/k\to0$. We determine the distance throughout the critical window for every such graph. We give the large deviation rate, a gamma bound for affine sections of the positive cone and the sharp worst acceptance probability for independent sampling on trees. For a fixed pendulum the topological entropy stabilizes in finite dimension, while metric entropy tends to zero at a rate determined by the invariant levels. The Morse index grows affinely under isometric inclusions.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} X r@{}}
\toprule
Setting & Conclusion & Section \\
\midrule
Motion & A convex invariant body and its rotating centre & \ref{g:body}\\
Liouville measure & Dimension tilt and chi-square fluctuations & \ref{g:measure}\\
Second variation & Curvature criterion and Morse indices & \ref{g:sense}\\
Growing graphs & Sharp thresholds for concentration and Gaussian approximation & \ref{g:tail}\\
Entropy & One function of the determinant for all dimensions & \ref{g:entropy}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Equations of motion}

Rod $i$ has unit direction $u_i$, length $l_i>0$ and carries a mass $m_i>0$ at its far end; the pivot is the origin; gravity is $-ge$ with $|e|=1$ and $g\ge 0$. Write $U=(u_1,\dots,u_n)\in\R^{k\times n}$ and
\begin{equation}\label{eq:data}
\mu_i=m_i+\dots+m_n,\qquad A_{ij}=l_il_j\,\mu_{\max(i,j)},\qquad b_i=l_i\mu_i,\qquad J=A^{-1}.
\end{equation}
The energy is
\begin{equation}\label{eq:H}
H=\tfrac12\tr(\dot U A\dot U^{T})+g\sum_i b_i\ip{e}{u_i}.
\end{equation}
The matrix $J$ is tridiagonal, with $J_{ii}=(m_i^{-1}+m_{i-1}^{-1})/l_i^2$ (and $m_0^{-1}=0$) and $J_{i,i+1}=-1/(m_il_il_{i+1})$. Since $A\mathbf e_1=l_1b$, we have $Jb=\mathbf e_1/l_1$. Let $\tau_i$ be the tension in rod $i$, and put $t_i=l_i\tau_i$, $T=\diag(t_1,\dots,t_n)$, $X=U^TU$, $w=U^Te$, $\zeta_i=|\dot u_i|^2$.

\begin{lemma}\label{lem:motion}
The motion satisfies
\begin{align}
\ddot U&=-\,U\,T\,J-\tfrac{g}{l_1}\,e\,\mathbf e_1^{T},\label{eq:motion}\\
(X\circ J)\,(t_i)_i&=\zeta-\tfrac{g}{l_1}\,w_1\mathbf e_1,\label{eq:tension}
\end{align}
and $\det(X\circ J)\ge\det J>0$, so \eqref{eq:tension} determines the tensions.
\end{lemma}

\begin{proof}
Let $x_p=\sum_{i\le p}l_iu_i$. Newton's law is $m_p\ddot x_p=-\tau_pu_p+\tau_{p+1}u_{p+1}-m_pge$ with $\tau_{n+1}=0$. Summing over $p\ge i$ and multiplying by $l_i$ gives $\ddot UA=-UT-g\,e\,b^T$; multiply by $J$. Differentiating $|u_i|^2=1$ twice gives $\ip{u_i}{\ddot u_i}=-|\dot u_i|^2$, which is \eqref{eq:tension}. As $X\succeq0$ has unit diagonal, Oppenheim's inequality gives $\det(X\circ J)\ge\det J\prod X_{ii}=\det J$.
\end{proof}

Every horizontal coordinate $y=(y_1,\dots,y_n)$ of the rods, in every direction of space, solves one and the same linear equation
\begin{equation}\label{eq:linear}
\ddot y=-\,y\,T\,J ,
\end{equation}
whose time-dependent coefficients are the $n$ tensions. The dimension only counts how many solutions of \eqref{eq:linear} are present.

\section{One flow for every dimension}

Put $F=(e,U,\dot U)\in\R^{k\times(2n+1)}$ and
\begin{equation}\label{eq:gram}
\Gamma=F^TF=\begin{pmatrix}1&w^T&v^T\\ w&X&Y\\ v&Y^T&Z\end{pmatrix},\qquad
N(\Gamma)=\begin{pmatrix}0&0&-\frac{g}{l_1}\mathbf e_1^T\\ 0&0&-TJ\\ 0&I&0\end{pmatrix}.
\end{equation}
By \eqref{eq:tension} the matrix $T$, hence $N$, is a function of $\Gamma$ alone.

\begin{theorem}\label{thm:oneflow}
\begin{enumerate}
\item[(a)] $\dot\Gamma=N(\Gamma)^T\Gamma+\Gamma N(\Gamma)$. The dimension $k$ does not appear.
\item[(b)] $\rank\Gamma$ and $\det\Gamma$ are constant along every motion.
\item[(c)] The states of the $n$-pendulum in $\R^k$, up to orthogonal maps fixing $e$, are the matrices $\Gamma\succeq0$ with $\Gamma_{ee}=X_{ii}=1$, $Y_{ii}=0$ and $\rank\Gamma\le k$. All $k\ge2n+1$ have the same reduced flow, and it contains the reduced flows for $k=2,\dots,2n$ as invariant subsets of its boundary.
\end{enumerate}
\end{theorem}

\begin{proof}
Equation \eqref{eq:motion} reads $\dot F=FN(\Gamma)$, which gives (a). Let $\dot G=G\,N(\Gamma(t))$ with $G(0)=I$. Then
\begin{equation}\label{eq:prop}
F(t)=F(0)G(t),\qquad \Gamma(t)=G(t)^T\Gamma(0)G(t),\qquad \det G(t)=1,
\end{equation}
the last because $\tr N=0$. This is (b). For (c), $F^TF=F'^TF'$ holds precisely when $F'=OF$ with $O$ orthogonal, and $O$ fixes $e$ because the first columns agree. A matrix $\Gamma\succeq0$ of rank at most $k$ factors as $F^TF$ with $F\in\R^{k\times(2n+1)}$, and the linear conditions say $|u_i|=1$ and $\ip{u_i}{\dot u_i}=0$.
\end{proof}

For $k=2n+1$ the rows of $F$ other than the vertical one are $2n$ solutions of \eqref{eq:linear}, and $\det\Gamma$ is the square of their Wronskian. The reduction of an $O(k)$-symmetric mechanical system to Gram matrices goes back to Albouy and Chenciner \cite{AC} for gravitating bodies; see also \cite{LMS}. The feature special to rods in a uniform field is that constraints and energy are linear in $\Gamma$.

\section{The body and its centre}\label{g:body}

Let $E_0=-g\sum b_i$ be the lowest energy. For $E>E_0$ define
\begin{equation}\label{eq:body}
\body=\Bigl\{\Gamma\succeq0:\ \Gamma_{ee}=1,\ X_{ii}=1,\ Y_{ii}=0,\ \tfrac12\tr(AZ)+g\,b^Tw=E\Bigr\}.
\end{equation}

\begin{theorem}\label{thm:body}
\begin{enumerate}
\item[(a)] $\body$ is compact and convex, of dimension $2n^2+n-1$, and contains positive definite matrices.
\item[(b)] $\det$ has a unique maximiser $\Gamma_E$ on $\body$, and $\Gamma_E$ is an equilibrium of the reduced flow.
\item[(c)] The function
\begin{equation}\label{eq:D}
D(\Gamma)=\log\frac{\det\Gamma_E}{\det\Gamma}=2\KL\bigl(\mathcal N(0,\Gamma)\,\big\|\,\mathcal N(0,\Gamma_E)\bigr)\in[0,\infty]
\end{equation}
is conserved and convex. It vanishes only at $\Gamma_E$ and is infinite precisely when $\rank\Gamma\le2n$. The sets $\{D\le\delta\}$, $\delta<\infty$, are compact, convex, nested and invariant.
\item[(d)] Every motion with $D<\infty$ satisfies, for all $t\in\R$,
\begin{equation}\label{eq:sandwich}
(1-r)\,\Gamma_E\preceq\Gamma(t)\preceq(1+r)\,\Gamma_E,\qquad r=D+\sqrt{D^2+2D}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The conditions are linear, so $\body$ is convex and closed. It is bounded because $|X_{ij}|\le1$ and $\frac12\tr(AZ)\le E-E_0$. For $s\in[0,1)$ and $c>0$ the matrix with $w_i=-s$, $X=ww^T+(1-s^2)I$, $Y=0$, $v=0$, $Z=cJ$ is positive definite and has energy $\frac{nc}2-gs\sum b_i$, which takes every value above $E_0$. The $2n+2$ conditions are independent, and $(2n+1)(n+1)-(2n+2)=2n^2+n-1$.

(b) $\log\det$ is strictly concave on positive definite matrices, so the maximiser exists, is unique and is positive definite. The flow maps $\body$ to itself and preserves $\det$, so it fixes the maximiser.

(c) and (d) Let $1+x_1,\dots,1+x_{2n+1}$ be the eigenvalues of $\Gamma_E^{-1/2}\Gamma\,\Gamma_E^{-1/2}$. Stationarity of $\log\det$ at $\Gamma_E$ along the affine section gives $\tr\Gamma_E^{-1}(\Gamma-\Gamma_E)=0$, that is $\sum x_i=0$. Hence
\begin{equation}\label{eq:phi}
D=\sum_i\varphi(x_i),\qquad \varphi(x)=x-\log(1+x)\ge0,
\end{equation}
which is twice the relative entropy in \eqref{eq:D}. Conservation is Theorem~\ref{thm:oneflow}(b), and convexity is that of $-\log\det$. Since $\varphi(x)\ge\frac{x^2}{2(1+x)}$ for $x\ge0$ and $\varphi(x)\ge\frac{x^2}2$ for $x\le0$, each $x_i$ satisfies $x_i^2\le2D(1+|x_i|)$, so $|x_i|\le D+\sqrt{D^2+2D}$. As $D$ is constant in time, this holds for all $t$.
\end{proof}

\begin{theorem}[the centre]\label{thm:centre}
Let $\theta>0$ be the solution of $\frac{n\theta}2+g\sum_ib_iw_i=E$ with
\begin{equation}\label{eq:w}
w_i=-\frac{2q_i}{1+\sqrt{1+4q_i^2}},\qquad q_i=\frac{g\,b_i}{\theta}.
\end{equation}
At $\Gamma_E$ one has $Y=0$, $v=0$ and
\begin{equation}\label{eq:centre}
X=ww^T+\diag(1-w_i^2),\qquad Z=\theta J,\qquad l_i\tau_i=\frac{\theta}{1-w_i^2}.
\end{equation}
The chain rotates as a rigid body in $n$ mutually orthogonal horizontal planes, with angular velocities $\omega_1<\dots<\omega_n$, where $\omega_j^2$ are the eigenvalues of $TJ$.
\end{theorem}

\begin{proof}
Time reversal $(U,\dot U)\mapsto(U,-\dot U)$ preserves $\body$ and $\det$, so uniqueness gives $Y=0$, $v=0$ and $\det\Gamma=\det(X-ww^T)\det Z$. For given $w$, Hadamard's inequality gives $\det(X-ww^T)\le\prod(1-w_i^2)$, with equality only for $X-ww^T$ diagonal. For given $K=\frac12\tr(AZ)$, the inequality of arithmetic and geometric means gives $\det Z\le(2K/n)^n\det J$, with equality only for $Z=\frac{2K}nJ$. It remains to maximise $\sum\log(1-w_i^2)+n\log(E-g\,b^Tw)$. Stationarity is $w_i/(1-w_i^2)=-gb_i/\theta$ with $\theta=2K/n$, whose root in $(-1,0]$ is \eqref{eq:w}; the energy increases with $\theta$, so $\theta$ is unique.

If $g>0$, the heights are constant, so the vertical row of \eqref{eq:motion} gives $w_it_i=-gb_i$ and $t_i=\theta/(1-w_i^2)$. If $g=0$, then $X=I$ and \eqref{eq:tension} reads $J_{ii}t_i=\theta J_{ii}$. The horizontal rows solve \eqref{eq:linear} with constant $T\succ0$. The matrix $T^{1/2}JT^{1/2}$ is an irreducible Jacobi matrix with positive spectrum, so its eigenvalues are positive and distinct. Constancy of $\Gamma$ means $F(t)=R(t)F(0)$ with $R(t)$ a one-parameter group of rotations fixing $e$, whose generator has eigenvalues $0,\pm i\omega_1,\dots,\pm i\omega_n$.
\end{proof}

\begin{example}[one rod]

For $m=l=1$ the body is $\{(w,\dot w):\dot w^2\le2(1-w^2)(E-gw),\ |w|\le1,\ E\ge gw\}$. Its determinant $2(1-w^2)(E-gw)-\dot w^2$ is the squared norm of horizontal angular momentum.
\end{example}

\begin{example}[equal rods, no gravity]\label{ex:golden}
For $m_i=m$, $l_i=l$, $g=0$ the rods are mutually orthogonal at the centre and
\[
\omega_j=2\sqrt{\frac{2E}{n\,m\,l^2}}\;\sin\frac{(2j-1)\pi}{4n+2},\qquad j=1,\dots,n.
\]
For the double pendulum $2\sin\frac\pi{10}=\phi^{-1}$ and $2\sin\frac{3\pi}{10}=\phi$ with $\phi=\frac{1+\sqrt5}2$, so $\omega_2/\omega_1=\phi^2$.
\end{example}

Indeed $ml^2J$ has sine modes with the first boundary reflecting and the last absorbing: the eigenvector at angle $\alpha=(2j-1)\pi/(2n+1)$ has entries $\cos((i-1/2)\alpha)$. The adjacent difference equation gives the displayed eigenvalues.

\subsection*{The order in physical space}

For $k\le2n$ the determinant vanishes, and a second conserved function orders the same body. Let $\Gamma_\perp$ be the Gram matrix of the horizontal parts of $U,\dot U$, that is $\begin{psmallmatrix}X&Y\\Y^T&Z\end{psmallmatrix}$ minus the rank-one matrix of $(w,v)$. Put $S=\diag(I,A)$, $\mathcal J=\begin{psmallmatrix}0&I\\-I&0\end{psmallmatrix}$ and $M=S\Gamma_\perp S$. The matrix $\mathcal JM$ has eigenvalues $\pm id_1,\dots,\pm id_n$ with $d_j\ge0$, the symplectic eigenvalues of $M$. Define $\sigma(\Gamma)=d_1+\dots+d_n$.

\begin{proposition}\label{prop:sigma}
The numbers $d_1,\dots,d_n$ are conserved, $\det\Gamma=\prod d_j^2/\det A^2$, and $\sigma$ is concave on all of $\body$, boundary included. For $k=2$ one has $\sigma=0$. For $k=3$ one has $\sigma=|L_z|$, the angular momentum about the vertical axis, and every motion with the largest $|L_z|$ at its energy is a steady rotation about that axis.
\end{proposition}

\begin{proof}
Let $F_\perp=(U_\perp,\dot U_\perp)$ be the horizontal rows of $(U,\dot U)$ and $P_\perp=\dot U_\perp A$. The angular momentum about $e$ is $L=U_\perp P_\perp^T-P_\perp U_\perp^T=F_\perp S\mathcal JSF_\perp^T\in\mathfrak{so}(k-1)$. By \eqref{eq:motion}, $\dot P_\perp=-U_\perp T$, so $\dot L=0$. The nonzero eigenvalues of $L$ are those of $\mathcal JSF_\perp^TF_\perp S=\mathcal JM$, which gives conservation and the cases $k=2,3$. The formula for $\det\Gamma=\det\Gamma_\perp$ is $\det M=\prod d_j^2$. Moreover
\[
2\sigma=\bigl\|M^{1/2}\mathcal JM^{1/2}\bigr\|_1=\tr\bigl(M^{1/2}(\mathcal JM\mathcal J^T)M^{1/2}\bigr)^{1/2}
\]
is the fidelity of $M$ and $\mathcal JM\mathcal J^T$. Fidelity is jointly concave and monotone in each argument \cite{BJL}, and the Schur complement $\Gamma\mapsto\Gamma_\perp$ is concave in the semidefinite order, so $\sigma$ is concave. Finally, let $L_z>0$ be maximal on $\{H=E\}$. It is linear in the momenta, so $dL_z\ne0$ there, and $dH\neq0$ because the velocities do not vanish. Lagrange's rule gives $dL_z=\nu\,dH$ with $\nu\ne0$, so the Hamiltonian flow of $H$ through this point is the rotation about $e$ at rate $1/\nu$.
\end{proof}

The superlevel sets of $\sigma$ in the whole body are therefore convex and invariant. In a given lower dimension one intersects them with a rank bound, which need not preserve convexity. In three dimensions vertical-plane motions have $\sigma=0$ and the maximum is attained by conical rotations.

\section{Liouville measure}\label{g:measure}

Let $\PP_{k,E}$ be the image on $\body$ of the normalised Liouville measure of the $n$-pendulum in $\R^k$ at energy $E$, and let $d\Gamma$ be Lebesgue measure on $\body$.

\begin{theorem}\label{thm:measure}
For $k\ge2n+1$,
\begin{equation}\label{eq:gibbs}
\PP_{k,E}(d\Gamma)\ \propto\ \det(X\circ J)\,(\det\Gamma)^{\frac{k-2n-2}2}\,d\Gamma\ \propto\ e^{-kD/2}\,\rho_E(d\Gamma),\qquad \rho_E=\det(X\circ J)\,e^{(n+1)D}\,d\Gamma .
\end{equation}
The measure $\rho_E$ does not depend on $k$. Conditionally on $D$, the law of the shape and of its whole future is the same for every $k\ge2n+1$.
\end{theorem}

\begin{proof}
On $Q=(S^{k-1})^n$ the kinetic metric is the restriction of $A\otimes I_k$ to $\bigoplus u_i^\perp$. In terms of the round measure $d\varsigma$ on $Q$ and Lebesgue measure on velocities, the Liouville measure is $\det(A\otimes I_k|_{T_UQ})\,d\varsigma\,d\dot U$. The complement of $T_UQ$ has the orthonormal basis $\mathbf e_i\otimes u_i$, so Jacobi's identity for complementary minors gives
\[
\det\bigl(A\otimes I_k|_{T_UQ}\bigr)=(\det A)^k\det\bigl(\ip{\mathbf e_i\otimes u_i}{(J\otimes I)\,\mathbf e_j\otimes u_j}\bigr)=(\det A)^k\det(X\circ J).
\]
Up to a constant, $d\varsigma\,d\dot U$ is Lebesgue measure $dU\,d\dot U$ on $\R^{k\times2n}$ conditioned on $X_{ii}=1$, $Y_{ii}=0$. The vertical row of $(U,\dot U)$ is $(w,v)$. The other $k-1$ rows form a $(k-1)\times2n$ matrix, whose Gram matrix $\Gamma_\perp$ has density proportional to $(\det\Gamma_\perp)^{(k-2n-2)/2}$, the Wishart density without its exponential factor \cite{Mu}. Here $\det\Gamma_\perp=\det\Gamma$, and the passage from $(w,v,\Gamma_\perp)$ to $\Gamma$ is a shear. The constraints and the energy are linear in $\Gamma$, so conditioning leaves Lebesgue measure on $\body$. Finally $\det\Gamma=\det\Gamma_E\,e^{-D}$.
\end{proof}

In \eqref{eq:gibbs} the number $k/2$ stands where an inverse temperature stands in a Gibbs measure, with $D$ as the energy. Increasing dimension favours the maximiser of the determinant.

\section{Fluctuations in high dimension}

\begin{theorem}\label{thm:high}
Let $E>E_0$, $g\ge0$, $\kappa=\frac{k-2n-2}2$ and $\dd=2n^2+n-1$.
\begin{enumerate}
\item[(a)] For $\kappa\ge4$ and $\delta>0$,
\begin{equation}\label{eq:tail}
\PP_{k,E}(D>\delta)\le C\,\kappa^{\dd/2}e^{-\kappa\delta},\qquad C=e^{2n(2n+1)}\,\frac{\prod_iJ_{ii}}{\det J}.
\end{equation}
\item[(b)] Outside a set of that measure, $(1-r)\Gamma_E\preceq\Gamma(t)\preceq(1+r)\Gamma_E$ holds for all $t\in\R$ simultaneously, with $r=\delta+\sqrt{\delta^2+2\delta}$.
\item[(c)] As $k\to\infty$, $kD$ converges in law to $\chi^2_{\dd}$. The limit does not depend on the masses, the lengths, gravity or the energy.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \eqref{eq:gibbs}, $\PP_{k,E}\propto\det(X\circ J)e^{-\kappa D}d\Gamma$, and $\det J\le\det(X\circ J)\le\prod J_{ii}$ by the inequalities of Oppenheim and Hadamard. The numerator of $\PP_{k,E}(D>\delta)$ is at most $\prod J_{ii}\,e^{-\kappa\delta}\vol\body$. For the denominator, restrict to the homothetic copy $\Gamma_E+s(\body-\Gamma_E)$ with $s=\kappa^{-1/2}\le\frac12$. There the numbers in \eqref{eq:phi} are $sx_i$ with $x_i\ge-1$ and $\sum x_i=0$. From $\varphi(y)\le\frac{y^2}{2(1-s)}$ for $y\ge-s$ and $\sum_{i=1}^{2n+1}x_i^2\le2n(2n+1)$ (a convex function on a simplex is largest at a vertex),
\[
\kappa D\le\kappa\,\frac{s^2\,2n(2n+1)}{2(1-s)}\le2n(2n+1).
\]
The copy has volume $\kappa^{-\dd/2}\vol\body$, so the denominator is at least $\det J\,e^{-2n(2n+1)}\kappa^{-\dd/2}\vol\body$.

(b) is Theorem~\ref{thm:body}(d), since $D$ is conserved.

(c) Put $\Delta=\Gamma_E^{-1/2}(\Gamma-\Gamma_E)\Gamma_E^{-1/2}$, which ranges over a neighbourhood of $0$ in a space of dimension $\dd$. By \eqref{eq:phi}, $D=\frac12\|\Delta\|_F^2+O(\|\Delta\|_F^3)$, and $\det(X\circ J)$ is continuous and positive at $\Gamma_E$. The density of $\sqrt\kappa\,\Delta$ converges to the standard Gaussian density on that space, by dominated convergence, since on the compact body \eqref{eq:phi} bounds $D$ below by a positive constant times $\|\Delta\|_F^2$. Hence $2\kappa D\to\chi^2_{\dd}$, and $2\kappa/k\to1$.
\end{proof}

In particular the deviation of the shape from its centre is $O_{\PP}(k^{-1/2})$ uniformly for all time at fixed data. Comparing with the linear equation at the central tensions and the same initial frame, \eqref{eq:sep} by variation of constants gives an additive error $O_{\PP}(t/\sqrt k)$ in the frame for positive $t$. The bound uses smoothness of the tensions and the bounded group at the centre.
\section{Tensions and the second variation}\label{g:sense}

\begin{theorem}\label{thm:tension}
Let $\Gamma(t)$ be a motion with $D<\infty$, let $G$ be its propagator \eqref{eq:prop}, and set $c_D=\sqrt{2n+1}\,e^{(D+1)/2}$. In the norm $\|B\|_E=\|\Gamma_E^{1/2}B\,\Gamma_E^{-1/2}\|$,
\begin{equation}\label{eq:amp}
\|G(s)^{-1}G(t)\|_E\le c_D\qquad\text{for all }s,t\in\R .
\end{equation}
If $F'$ is a second motion of the same energy in the same space, with $t_i'=l_i\tau_i'$ in place of $t_i=l_i\tau_i$, then for $t\ge0$ and a constant $C_E$ depending on $E$ and the rods only,
\begin{equation}\label{eq:sep}
\bigl\|(F'-F)(t)\,\Gamma_E^{-1/2}\bigr\|\le c_D\Bigl(\bigl\|(F'-F)(0)\,\Gamma_E^{-1/2}\bigr\|+C_E\int_0^t\max_i\bigl|t_i'(s)-t_i(s)\bigr|\,ds\Bigr).
\end{equation}
\end{theorem}

\begin{proof}
Put $P(t)=\Gamma_E^{-1/2}\Gamma(t)\Gamma_E^{-1/2}$ and $B=\Gamma_E^{1/2}G(s)^{-1}G(t)\Gamma_E^{-1/2}$. Then $P(t)=B^TP(s)B$, so $\|B\|^2\le\lambda_{\max}(P(t))/\lambda_{\min}(P(s))$. By \eqref{eq:phi} the matrix $P$ has trace $2n+1$ and determinant $e^{-D}$. Hence $\lambda_{\max}\le2n+1$, the product of all eigenvalues but the smallest is at most $(1+\frac1{2n})^{2n}<e$, and $\lambda_{\min}>e^{-D-1}$. For \eqref{eq:sep}, $\dot F'-\dot F=(F'-F)N+F'(N'-N)$ gives
\[
(F'-F)(t)=(F'-F)(0)G(t)+\int_0^tF'(s)(N'-N)(s)\,G(s)^{-1}G(t)\,ds,
\]
and $F'(N'-N)=(0,0,-U'(T'-T)J)$ with $U'$ bounded.
\end{proof}

Two motions with the same tension histories never separate by more than the factor $c_D$. All further separation is carried by $n$ scalar functions of time, whatever the dimension.

\begin{theorem}\label{thm:second}
Let $\xi$ be a variation of $U$ along a motion, $\xi_i\perp u_i$, and let $z_i=\ip{\xi_i}{\dot u_i}$. The covariant linearised equation is $D_t^2\xi+\mathcal R\xi=0$ with
\begin{equation}\label{eq:second}
\ip{\mathcal R\xi}{\xi}_A=\sum_il_i\tau_i\,|\xi_i|^2-z^T(X\circ J)^{-1}z .
\end{equation}
For $g=0$, wherever the angle between $u_i$ and $u_{i+1}$ is at most $90^\circ$ for every $i$, no rod is in compression and all sectional curvatures of the kinetic metric are nonnegative, in every dimension.
\end{theorem}

\begin{proof}
The configuration space is a submanifold of the flat space $(\R^{k\times n},\tr(\cdot\,A\,\cdot^T))$ with normal vectors $U\diag(\nu)J$. As in \eqref{eq:tension}, the second fundamental form is $\mathrm{II}(\xi,\eta)=-U\diag(\nu)J$ with $(X\circ J)\nu=(\ip{\xi_i}{\eta_i})_i$, and $\ip{U\diag(\nu)J}{U\diag(\nu')J}_A=\nu^T(X\circ J)\nu'$. Write $S=(X\circ J)^{-1}$ and $a_i=|\xi_i|^2$. Gauss's equation gives $\ip{R(\xi,\dot U)\dot U}{\xi}=a^TS\zeta-z^TSz$. The potential $V=g\sum b_i\ip e{u_i}$ is linear on the flat space, so $\nabla^2V(\xi,\xi)=dV(\mathrm{II}(\xi,\xi))=-\frac g{l_1}w_1(Sa)_1$. The sum is $a^TS(\zeta-\frac g{l_1}w_1\mathbf e_1)-z^TSz=\sum a_it_i-z^TSz$ by \eqref{eq:tension}.

Let $g=0$ and $\ip{u_i}{u_{i+1}}\ge0$ for all $i$. Then $X\circ J$ is a nonsingular $M$-matrix, so $S\ge0$ entrywise and $(t_i)=S\zeta\ge0$. For any $\xi,\eta$ with $z_i=\ip{\xi_i}{\eta_i}$, $a_i=|\xi_i|^2$ and $a'_i=|\eta_i|^2$, one has $\frac12(a_ia'_j+a_ja'_i)\ge\sqrt{a_ia'_ia_ja'_j}\ge|z_iz_j|$, so $a^TSa'-z^TSz\ge0$.
\end{proof}

For $k=2$ and $g=0$ the curvature form is $\sum_{i<j}S_{ij}(\xi_i\eta_j-\xi_j\eta_i)^2$, which is Preston's formula \cite{P1} for the plane chain; compare \cite{P2} for the string. A free chain can put a rod in compression only by folding a joint past $90^\circ$.

\begin{corollary}\label{g:curv}
At a free configuration the following conditions are equivalent: all sectional curvatures are nonnegative, no velocity puts a rod into compression, and each adjacent scalar product is nonnegative.
\end{corollary}
\begin{proof}
For $C=X\circ J$ tridiagonal, $S_{i,i+1}$ is $-C_{i,i+1}$ times the product of the two complementary end principal minors divided by $\det C$, by cofactor expansion. Its sign is that of $X_{i,i+1}$. If negative, take a nonzero velocity supported on $i+1$. Then $t_i<0$, and with a nonzero variation supported on $i$ the curvature numerator is negative by \eqref{eq:second}. Theorem~\ref{thm:second} gives the converse.
\end{proof}
\begin{theorem}\label{g:index}
Consider a trajectory on $[0,T_0]$ in an $r$-dimensional linear subspace containing the field direction when $g>0$. For fixed endpoints let $i_k,\nu_k$ denote the index and nullity of the action in dimension $k\ge r$. Let $i_*,\nu_*$ be those of the Dirichlet form
\[
 \int_0^{T_0}\bigl(q'^TAq'-q^TT(t)q\bigr)\,dt
 \quad\text{on }H^1_0([0,T_0],\R^n).
\]
Then $i_k=i_r+(k-r)i_*$ and $\nu_k=\nu_r+(k-r)\nu_*$. In particular the same law holds at each conjugate time for its multiplicity.
\end{theorem}
\begin{proof}
Take the ambient second variation with the constraint multipliers $t_j$ held at their trajectory values. The kinetic term gives $\tr(\xi' A\xi'^T)$, the linear potential has zero ambient Hessian and the constraint term gives $-\sum t_j|\xi_j|^2$. Restrict to tangent variations. Their components along each fixed perpendicular unit vector are arbitrary Dirichlet functions and split orthogonally for this quadratic form. The nullspace consists of the Jacobi fields vanishing at both ends by integration by parts.
\end{proof}
\section{Connected pinned linkages}

Let $\mathcal G$ be a connected simple graph on vertices $0,1,\dots,N$ with edge set $\mathcal E$. Vertex $0$ is pinned at the origin, vertex $p\ge1$ carries mass $m_p>0$ at $x_p\in\R^k$, and each edge is a rigid rod of given length. The $n$-pendulum is the path. Let $\Gamma$ be the Gram matrix of $e,x_1,\dots,x_N,\dot x_1,\dots,\dot x_N$, and let $\body$ be the set of $\Gamma\succeq0$ with $\Gamma_{ee}=1$, the given rod lengths, rod lengths constant in time, and energy $E$.

\begin{theorem}\label{thm:linkage}
Let $E$ exceed the potential energy of some realisation with $e,x_1,\dots,x_N$ linearly independent, and let $k\ge2N+1$. On the set $\det\Gamma>0$, which has full Liouville measure on the regular energy shell, the linkage in $\R^k$ is one flow on the interior of the compact convex set $\body$, of dimension $\dd=(2N+1)(N+1)-2|\mathcal E|-2$. The determinant is conserved and has a unique maximiser $\Gamma_E$, which is a rigid rotation. The bound \eqref{eq:sandwich} holds, $kD\to\chi^2_{\dd}$ in law, and $\PP_{k,E}(D>\delta)\le C\kappa^{\dd/2}e^{-\kappa\delta}$ for large $\kappa=\frac{k-2N-2}2$, with $C$ depending on the linkage and $E$.

If $g=0$, the shape at the centre is the realisation for which the simplex $0,x_1,\dots,x_N$ has largest volume. The inverse of its Gram matrix $X^TX$, $X=(x_1,\dots,x_N)$, is supported on $\mathcal G$, and the tension divided by the length of rod $(p,q)$, for $p,q\ge1$, is $-\frac{2E}N\bigl((X^TX)^{-1}\bigr)_{pq}$.
\end{theorem}

\begin{proof}
Let $B\in\R^{N\times|\mathcal E|}$ be the incidence matrix without the row of vertex $0$, $M=\diag(m_p)$, and let $s_\alpha$ be tension over length of rod $\alpha$. Newton's law is
\[
\ddot X=-X\,\Lambda\,M^{-1}-g\,e\mathbf 1^T,\qquad \Lambda=B\diag(s)B^T .
\]
The rods are the columns $R_\alpha=XB_\alpha$ of $R=XB$, and constancy of $|R_\alpha|^2$ gives $\mathsf Cs=(|\dot R_\alpha|^2-g\ip{R_\alpha}{e}\mathbf 1^TB_\alpha)_\alpha$ with $\mathsf C=(R^TR)\circ(B^TM^{-1}B)$. This $\mathsf C$ is the Gram matrix of the constraint gradients $R_\alpha B_\alpha^T$ in the metric $M^{-1}$. If $\sum c_\alpha R_\alpha B_\alpha^T=X\sum c_\alpha B_\alpha B_\alpha^T=0$ and $X$ has rank $N$, then $\sum c_\alpha B_\alpha B_\alpha^T=0$ and all $c_\alpha=0$, because the matrices $B_\alpha B_\alpha^T$ of distinct edges are linearly independent. So $\mathsf C\succ0$ on $\{\det\Gamma>0\}$, the vector field is smooth there and has the form $\dot\Gamma=N^T\Gamma+\Gamma N$ with $\tr N=0$, and the compact sets $\{D\le\delta\}$ are invariant. The set $\body$ is bounded because $\mathcal G$ is connected to the pin. The proofs of Theorems~\ref{thm:oneflow}, \ref{thm:body}, \ref{thm:measure} and \ref{thm:high} apply with $\det\mathsf C$ in place of $\det(X\circ J)$; the lower bound for the denominator in \eqref{eq:tail} uses only that $\det\mathsf C$ is bounded below near $\Gamma_E$.

Let $g=0$. The symmetries $e\mapsto-e$ and $t\mapsto-t$ give $w=0$, $v=0$, $Y=0$ at $\Gamma_E$, so $\det\Gamma_E=\det(X^TX)\det Z$. The velocity factor is largest for $Z=\frac{2E}NM^{-1}$, and $\det(X^TX)=(N!\vol)^2$ is maximised over the realisations. Stationarity says that $(X^TX)^{-1}$ is a combination of the matrices $B_\alpha B_\alpha^T$. At an equilibrium $0=\dot Y=Z-X^TX\Lambda M^{-1}$, so $\Lambda=\frac{2E}N(X^TX)^{-1}$, whose $(p,q)$ entry is $-s_{(p,q)}$.
\end{proof}

The extremal shape is the positive definite completion of largest determinant with entries prescribed on a graph, the matrix that arises in covariance selection \cite{De,GJSW}. For the free $n$-pendulum it is the chain with all rods mutually orthogonal. Springs of zero rest length between vertices add a linear term to the energy and a constant matrix to $\Lambda$, and the first part of the theorem holds for them with the same proof.

\paragraph{Regularity and the measure.}
Here the regular shell uses the independent edge constraints and their tangent equations. The count of affine conditions follows from independence of $B_\alpha B_\alpha^T$ in each block, and the velocity block of the energy. To verify the density, use the constant mass metric in the ambient configuration space. In orthonormal coordinates the two sets of delta functions, on the constraints $|R_\alpha|^2/2$ and on their differentials applied to velocity, each contribute a reciprocal normal Jacobian $(\det\mathsf C)^{-1/2}$. Multiplication by $\det\mathsf C$ thus gives intrinsic position and fibre volumes, up to a constant. The horizontal Gram calculation is unchanged. The regular measure is finite: the fibre integral is proportional to $(E-V)^{(kN-|\mathcal E|)/2-1}$ on $V<E$, with nonnegative exponent, and a bounded smooth semialgebraic locus has finite volume. For the last assertion cover by the finitely many coordinate projections with a maximal tangent minor, bounded below by a dimensional constant by Cauchy--Binet. Their regular fibres have uniformly bounded finite cardinality by the polynomial degree bound. Zero velocity contributes no regular mass.

Full rank is dense even at a regular state of lower rank. Join its Gram matrix to a positive definite state by a line segment. The square root varies continuously and can be placed in the given ambient space by one fixed isometry matching the original state, keeping the common first unit column fixed by a continuous rotation. Thus the determinant cannot vanish on a regular open set. Real analyticity gives a null set. All finite-deficit motions stay in a compact regular region and exist for every time.

\begin{proposition}\label{g:gravity}
For arbitrary gravity write $Q=X^TX$, $w=X^Te$, $P=Q-ww^T$ at the centre, $m=(m_1,\ldots,m_N)^T$ and $\theta=2(E-gm^Tw)/N$. Then
\[
 Z=\theta M^{-1},\qquad \Lambda=\theta P^{-1},\qquad
 \Lambda w=-g m .
\]
Thus the inverse horizontal Gram matrix is supported on the graph even in gravity. Off-diagonal entries of $\Lambda$ give the negatives of the tensions per length, and its row sums give those at the pin.
\end{proposition}
\begin{proof}
Time reversal and the velocity determinant maximisation give the asserted $Z$ and zero mixed velocity block. At a fixed point, differentiating $X^T\dot X=0$ gives $\theta I=Q\Lambda+gw m^T$ and differentiating $e^T\dot X=0$ gives $w^T\Lambda=-g m^T$. Substitution gives $P\Lambda=\theta I$. Read the entries of $B\diag(s)B^T$.
\end{proof}

\section{Two sharp dimension thresholds}\label{g:tail}
\begin{maintheorem}\label{g:threshold}
For the graphs of Theorem~\ref{thm:linkage}, put $m_0=|\mathcal E|$, $d=\dim\body$ and $\kappa=(k-2N-2)/2$. For $\kappa>0$ there is stochastic domination
\[
 \kappa D\ \le_{\rm st}\ \operatorname{Gamma}(d+m_0,1),
\]
where the second parameter is the rate. In any sequence of these problems, allowing all metric data to vary,
\[
 D\longrightarrow0\ \text{in probability}\quad\Longleftrightarrow\quad N^2/k\longrightarrow0 .
\]
If also $N\to\infty$ in this regime, $kD/d\to1$ in probability. The same threshold characterizes convergence to zero of the supremum over all times of
$\|\Gamma_E^{-1/2}\Gamma(t)\Gamma_E^{-1/2}-I\|_F$.
\end{maintheorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.94]
\begin{scope}[shift={(3.1,2.7)}]
\foreach \a/\col in {1/PaleBlue,.78/PaleTeal,.5/PaleOchre}{
\path[draw=Ink!65,fill=\col,thick] plot[domain=0:360,samples=181,variable=\t] ({3*\a*cos(\t)},{2.15*sin(\t)*\a}) -- cycle;}
\fill[Ink] (0,0) circle (2pt);
\node[below left] at (0,0) {$\Gamma_E$};
\draw[->,thick,Rust] (0,0) -- (2.88,1.34) node[right] {$H$};
\foreach \a in {.5,.78,1} \fill[Rust] ({2.52*\a},{1.172*\a}) circle (2.2pt);
\node at (0,-2.57) {One rod, $g=0$, $2E=1$};
\end{scope}
\begin{scope}[shift={(8.1,.9)}]
\draw[->,Ink] (0,0)--(6.6,0) node[right] {$t$};
\draw[->,Ink] (0,0)--(0,4.15) node[above] {$r$};
\draw[thick,Blue] plot[domain=.002:6.2,samples=120] (\x,{3.3*sqrt(1-exp(-\x))});
\draw[dashed,Teal] (0,3.3)--(6.25,3.3);
\foreach \r in {.5,.78} {
\pgfmathsetmacro{\t}{-ln(1-\r*\r)}
\draw[densely dotted] (0,{3.3*\r})--(\t,{3.3*\r})--(\t,0);
\fill[Rust] (\t,{3.3*\r}) circle(2.2pt);}
\node at (3.6,1.7) {$r(t)=\sqrt{1-e^{-t}}$};
\node at (3.4,-.75) {Deficit $t=D$ on the ray};
\end{scope}
\end{tikzpicture}
\caption{Radial inversion in the proof of Theorem~\ref{g:threshold}. The left disc in $(w,\dot w)$ is drawn with unequal axis scales. On each ray its determinant is $1-r^2$. For every graph the inverse radius is concave, which bounds the entire distribution.}
\label{fig:inv}
\end{figure}

\begin{proof}
Work in the affine space of normalized deviations. On a ray $\Delta=rH$, $\|H\|_F=1$, the function $t=D$ rises strictly from zero to infinity by strict convexity and the singular boundary. Its inverse $r(t)$ is concave. Write $C(r)=\mathsf C(\Gamma)$, affine and positive definite. Up to a constant the density of $t$ on the ray is
\[
 e^{-\kappa t} r(t)^{d-1}r'(t)\det C(r(t)).
\]
After division by $e^{-\kappa t}t^{d+m_0-1}$ the remaining factors are $(r/t)^{d+m_0-1}$, $r'$ and $\det(C(r)/r)$. Each decreases since $C(r)/r=C(0)/r+C'(0)$. Integration over directions preserves monotonicity. The normalized densities cross at most once, proving the stochastic bound. This argument applies to every bounded affine section of the positive cone with positive definite centre and an affine positive matrix weight of this size.

Here $m_0\le N(N+1)/2$ and $N^2\le d\le 2N^2+3N$. The upper bound gives sufficiency by its mean. For necessity suppose $k\le C_0d$ along a subsequence. Uniformly for $r\le1/2$,
\[
 D=\tfrac12r^2+O(r^3),\qquad
 (1-r)C(0)\preceq C(r)\preceq(1+r)C(0).
\]
The first estimate follows by summing the scalar expansion using $\sum|\lambda_i(H)|^3\le1$. The second follows by positivity of the linear Gram map defining $\mathsf C$. All these rays exist up to $r=1/2$. On a sufficiently small fixed ball $r\le2a$, the density relative to its central value lies between $e^{-d/8}$ and $e^{d/8}$, even if $\kappa$ is negative. The probability of $r\le a$ is therefore at most $2^{-d}e^{d/4}$. By \eqref{eq:phi}, small $D$ forces all eigenvalue deviations small and then $r^2\le4D$. This proves necessity and the uniform-in-time equivalence.

Finally put $r_0=\sqrt{d/\kappa}$ when $d\to\infty$ and $d/\kappa\to0$. The gamma bound and $r^2\le4D$ near zero give $r\le C r_0$ with probability tending to one for a fixed sufficiently large $C$. For $x=r/r_0\in[0,C]$ the radial density, apart from a common constant, is
\[
 x^{d-1}\exp\{-d x^2/2+o(d)\}
\]
uniformly in direction, by the preceding estimates. The strict maximum of $\log x-x^2/2$ at one gives convergence of $x$ to one, by comparing the integrals outside and inside any smaller interval about one. The part near zero is bounded directly by integrating $x^{d-1}$. Now $D\sim r^2/2$ in probability and $2\kappa/k\to1$.
\end{proof}

\begin{maintheorem}\label{g:tv}
Under Theorem~\ref{g:threshold}, with an absolute constant,
\[
 d_{\rm TV}(\mathcal L(kD),\chi^2_d)
 \ \le\ C\big(\sqrt{N/k}+N^2/k\big).
\]
If $N\to\infty$ and $N^2/k\to0$, then $(kD-d)/\sqrt{2d}$ converges to the standard normal law. In the same regime $kD/d$ satisfies a large deviation principle with speed $d$ and rate
\[
 I(z)=(z-1-\log z)/2 \quad(z>0),\qquad I(z)=+\infty\quad(z\le0).
\]
\end{maintheorem}

\begin{proof}
The radial argument above gives the rate directly. On compact subintervals of $0<x<\infty$ the logarithm of the rescaled density divided by $d$, apart from normalization, tends uniformly to $\log x-x^2/2$ and $kD/d=x^2+o(1)$. Comparison with intervals about one gives the local upper and lower bounds. Integrating $x^{d-1}$ down to zero gives an arbitrarily large rate as the interval shrinks. For $kD/d$ large the same follows by the gamma bound using the exponential moment of order $1/2$ of $\kappa D$. This gives the closed and open set bounds by finite coverings. The normal limit follows from the total variation estimate by summing independent squares.

To prove that estimate we may take $\kappa\ge C_0N^2$ for a sufficiently large absolute $C_0$. Put $p=2N+1$. The normalized deviations $H=\Delta$ run in a traceless linear space $V$ of symmetric matrices of order $p$, with Frobenius projection $\Pi$. Tracelessness follows by stationarity at the maximum. The density on $I+H\succ0$ is proportional to
\[
 \exp(-\kappa D+W),\qquad D=-\log\det(I+H),\qquad W=\log\det(I+L H).
\]
Here $L H=R^T(I_N\otimes H)R$ for an isometry $R$. Indeed write the columns for the constraint Gram matrix as
$(M^{-1/2}B_\alpha)\otimes(\Gamma_E^{1/2}\widetilde B_\alpha)$,
where $\widetilde B_\alpha$ embeds $B_\alpha$ in the position coordinates. Normalize this column matrix on the right by the inverse square root of its Gram matrix. Consequently
\[
 \|LH\|_{\rm op}\le\|H\|_{\rm op},\qquad
 \|LH\|_F\le\sqrt N\,\|H\|_F .
\]

\paragraph{Two scales.}
Use expectations conditional on $r=\|H\|_F\le1/3$. The cost of this restriction, and even the probability of $r>1/4$, are $O(e^{-c\kappa})$ by the gamma bound and convexity along rays. We have
\[
 \mathbb E r^j\le C_j(N/\sqrt\kappa)^j,\qquad
 \mathbb E\|H\|_{\rm op}^j\le C_j(N/\kappa)^{j/2}\quad(j=2,4).
\]
The first follows from $D\ge cr^2$ on the ball. For the second, the negative log density has Hessian at least $c\kappa I$ there by differentiating $D$ and using concavity of $W$. Thus $H-\mathbb EH$ in every unit Frobenius direction has moment generating function bounded by $\exp(t^2/(2c\kappa))$. Indeed factor out $\exp(-c\kappa r^2/2)$, complete the square in the tilted integral and apply Pr\'ekopa's marginal theorem \cite{Pr} to the translated Gaussian times the remaining log concave factor, extended by zero. Bound the resulting concave logarithm by its tangent at zero. Apply this estimate to the projections of $uu^T$ for a $1/4$-net of the unit sphere in $\R^p$ of size at most $9^p$ by volume packing. The largest absolute quadratic form on the net controls half the operator norm. Integrating the union bound gives the second estimate for the centred matrix.

To control the mean, integrate the gradient of the density with a smooth radial cutoff equal to one up to $1/4$ and zero near $1/3$, with bounded derivative. Cutoff errors are exponentially small. Since $\nabla D=H+O_F(\|H^2\|_F)$ and $\|\nabla W\|_F\le C\sqrt{N m_0}$, writing $a=\|\mathbb EH\|_F$ gives
\[
 a\le C\big[(\sqrt{N/\kappa}+a)N/\sqrt\kappa+N^{3/2}/\kappa\big]
\]
by Cauchy--Schwarz on $\|H\|_{\rm op}r$. Absorption gives $a=O(N^{3/2}/\kappa)$, proving both estimates. In particular
$\mathbb E\tr H^4\le C N^3/\kappa^2$.

\paragraph{Cancellation of the cubic term.}
Use the vector field $U=H+\Pi(H^2)/3$ in $V$. Then
\[
 \ip{\nabla D}U=2D+O(\tr H^4),\qquad
 \operatorname{div}U=d+\ell(H).
\]
Indeed the cubic coefficient on both sides is $-2\tr H^3/3$, and projecting can only decrease the Frobenius norm of $H^2$. For an orthonormal basis $F_i$ of $V$,
$\ell(H)=\frac23\tr(H\sum_i F_i^2)$. Extending the basis to all matrices and summing $F_i^TF_i$ gives $pI$, so $\|\ell\|\le Cp^{3/2}$. Also
\[
 \ip{\nabla W}U=\tr(LH)+O(N r^2+N^{3/2}\|H^2\|_F)
\]
by expanding the inverse to first order with bounded remainder. The linear term has norm at most $\sqrt{N m_0}$. The centred projection estimate and the bound on $a$ therefore give
\[
 \mathbb E\big(|\ell(H)|+|\ip{\nabla W}U|\big)
 \le C(N^{3/2}/\sqrt\kappa+N^3/\kappa).
\]

Put $Y=\kappa D$, $\alpha=d/2$, and let $p_\alpha$ be the unit rate gamma density of shape $\alpha$. For smooth $|g|\le1$ subtract its gamma mean to obtain $g_0$. The function
\[
 f(y)=\frac{\int_0^y g_0(t)p_\alpha(t)\,dt}{y p_\alpha(y)}
 \quad\text{satisfies}\quad y f'+(\alpha-y)f=g_0 .
\]
We have $\|f\|_\infty\le C/\sqrt\alpha$, $\|yf'\|_\infty\le4$. For $y\le\alpha$ use the lower integral and for $y\ge\alpha$ the upper one. Substitution $t=y e^{\mp s}$, respectively, bounds the ratio by twice the integral on $s\ge0$ of $\exp[-c\alpha\min(s^2,s)]$. Integrating $(tp_\alpha)'=(\alpha-t)p_\alpha$ on the same side gives $|(\alpha-y)f|\le2$.

Integrate the divergence of $U f(Y)/2$ times the cut off density. Replacing $\kappa\ip{\nabla D}U/2$ by $Y$ gives
\[
 |\mathbb E g_0(Y)|\le
 C\left[\frac{N^{3/2}/\sqrt\kappa+N^3/\kappa}{\sqrt d}
 +\mathbb E\frac{\tr H^4}{D}+e^{-c\kappa}\right].
\]
Indeed the error multiplying $f$ uses $\kappa\mathbb E\tr H^4$ and the one multiplying $f'$ uses $|Y f'|\le4$. The quotient is bounded by $C\|H\|_{\rm op}^2$. Removing the cutoff and conditioning costs exponentially little. Smooth tests suffice by regularity of measures. This proves the estimate for $2\kappa D$. Changing the gamma scale by the factor $k/(2\kappa)$ costs at most $\sqrt\alpha\,|\log(k/(2\kappa))|$ in total variation, since differentiating the density in log scale has integral norm $\mathbb E|Y_\alpha-\alpha|\le\sqrt\alpha$ for a gamma variable $Y_\alpha$. This finishes the proof.
\end{proof}

The argument uses only a traceless section of size $O(N)$, dimension comparable to $N^2$, and a compression of $O(N)$ copies of the variable in the determinant weight. It applies with the corresponding constants to every such section.

\subsection*{Gaussian approximation to the whole state}
There is a second dimension threshold. For comparison, Bubeck, Ding, Eldan and R\'acz \cite{BDER} and Jiang and Li \cite{JL} obtained the cubic scale for the Wishart comparison with the Gaussian orthogonal ensemble. R\'acz and Richey \cite{RR} found its limiting distance in the critical window. Here the affine constraints and the additional determinant can both vary. The parameter in the limit can be computed in the tangent space at the centre.

Use $V,L,H$ from the preceding proof. Let $G$ be standard Gaussian in $V$ for the Frobenius metric, put $b=k/2$, and write $\Phi$ for the standard normal distribution function. Define
\[
 T(G)=\frac{\tr(G^3)/3+\tr(LG)}{\sqrt b},\qquad v=\operatorname{Var} T(G).
\]
\begin{maintheorem}\label{g:whole}
For the graphs of Theorem~\ref{thm:linkage}, write
$\delta=d_{\rm TV}(\mathcal L(\sqrt b\,H),\mathcal L(G))$. Then
\[
 \delta\le C\sqrt{N^3/k},\qquad
 \delta=2\Phi(\sqrt v/2)-1+o(1)\quad(N\to\infty).
\]
The error is uniform over the data, and $cN^3/k\le v\le CN^3/k$ for $N\ge3$ with absolute positive constants. Thus for every sequence with $N\to\infty$, $\delta\to0$ precisely when $N^3/k\to0$, and $\delta\to1$ precisely when $N^3/k\to\infty$.
\end{maintheorem}
\begin{proof}
First take $\kappa\ge C_0N^2$ as above. Write $\gamma$ for the law of $G$ and $p$ for the density of $\sqrt b\,H$ relative to $\gamma$. In coordinates $H=G/\sqrt b$ its log density, up to a constant, is
\[
 A=-\kappa D+W+b\|H\|_F^2/2 .
\]
Use the smooth cutoff $\eta(H)$ above, and set $f=\eta\sqrt p$ normalized to have unit $L^2(\gamma)$ norm. The removed probability is exponentially small. On the support of the cutoff
\[
 \|\nabla_G A\|_F\le C b^{-1/2}
 (N r+b\|H^2\|_F+N^{3/2}).
\]
The moment bounds under the constrained law therefore give
$\int\|\nabla_G f\|_F^2\,d\gamma\le C N^3/k$, including the derivative of $\eta$.

We recall the Gaussian inequalities
\[
 \operatorname{Var}_\gamma f\le\int\|\nabla f\|^2\,d\gamma,\qquad
 \int f^2\log f^2\,d\gamma\le2\int\|\nabla f\|^2\,d\gamma .
\]
Indeed put $P_s h(x)=\mathbb E h(e^{-s}x+\sqrt{1-e^{-2s}}G)$. Differentiating and integrating by parts gives
$-\partial_s\int\psi(P_s h)\,d\gamma=\int\psi''(P_s h)\|\nabla P_s h\|^2\,d\gamma$.
Use $\nabla P_s=e^{-s}P_s\nabla$ and integrate to infinity for $\psi(t)=t^2$ and $h=f$. For $\psi(t)=t\log t$ take $h=f^2+\epsilon$, use
$\|P_s\nabla h\|^2\le 4P_s h\,P_s\|\nabla f\|^2$ and let $\epsilon\downarrow0$. The variance argument also applies to polynomials. Cauchy--Schwarz on $(f-1)(f+1)$ proves the asserted upper bound, trivial for the remaining smaller $k$ after enlarging $C$.

\paragraph{The critical range.}
Consider any sequence with $N^3/k$ bounded. Under $\gamma$, for each fixed $j$,
$\mathbb E\|G\|_{\rm op}^j=O_j(N^{j/2})$ by the same net argument, and $\mathbb E\|G\|_F^j=O_j(N^j)$. Since $\nabla T=(\Pi G^2+L^*I)/\sqrt b$, Gaussian variance gives $v\le CN^3/k$ for all $k$. For the reverse bound, $V$ contains the whole traceless symmetric velocity block, by Proposition~\ref{g:gravity} and the energy constraint. In particular its off-diagonal entries $G_{ij}$ there are independent Gaussians of variance $1/2$, independent of the other entries. Each triangle in this block contributes $2G_{ij}G_{jl}G_{li}/\sqrt b$ orthogonally to all other monomials after like terms are collected. Thus $v\ge\binom N3/(2b)$.

With probability tending to one, $\eta=1$. Expansion gives
\[
 A=T(G)+(N+1)r^2/2-b\tr H^4/4-\tr((LH)^2)/2+o_{\PP}(1).
\]
Indeed the remaining terms on $r<1/4$ are bounded by a constant times
$(N\|H\|_{\rm op}+b\|H\|_{\rm op}^3)r^2$.
The three even terms have bounded expectations in absolute value and variances tending to zero. For the variance bound their gradient norms in $G$ are bounded in sum by
$C(Nr+b\|H\|_{\rm op}^2 r)/\sqrt b$, which tends to zero in $L^2$.

Along a subsequence with $v\to v_*$ we have $T\Rightarrow\mathcal N(0,v_*)$. Here is a short verification. Let $T_1$ be its orthogonal projection onto linear functions under $\gamma$, and $U=T/3+2T_1/3$. Then
\[
 (-\Delta_G+G\cdot\nabla)U=T .
\]
Indeed the Laplacian of the cubic is linear and equals twice its linear projection by Gaussian integration by parts on monomials. Consequently
$\mathbb E[T h(T)]=\mathbb E[h'(T) J]$ with $J=\ip{\nabla T}{\nabla U}$ of mean $v$. The gradients of $T,U$ have bounded fourth moments by the estimates above, while their Hessian operator norms are bounded by $2\|G\|_{\rm op}/\sqrt b$. Hence $\operatorname{Var}J=o(1)$ by the variance inequality. Taking $h(t)=e^{ist}$ gives the characteristic function equation $\varphi'(s)=-s v\varphi(s)+o(1)$ uniformly on bounded intervals. This proves the limit.

The entropy bound makes $f^2$ uniformly integrable under $\gamma$. Thus on $\eta=1$ the deterministic shift in $\log f^2=T+\mathrm{constant}+o_{\PP}(1)$ stays bounded. Divergence to either infinity contradicts tightness or uniform integrability and unit mean. Every limiting shift is $-v_*/2$ by the exponential moment of a normal variable and unit mean. It follows that $\frac12\int|f^2-1|\,d\gamma$ tends to $2\Phi(\sqrt{v_*}/2)-1$, by integrating on either side of the crossing at one. This proves the formula for bounded ratios. Through this point the argument for the upper bound and the critical formula also works on the general traceless sections above, with $b-\kappa=O(N)$. The lower bound on $v$ used the free velocity block.

\paragraph{Separation for every graph.}
Suppose $N^3/k\to\infty$. Split the normalized Gram matrix as
\[
 I+H=\begin{pmatrix}Q&Y\\Y^T&Z\end{pmatrix}
\]
with $Z$ the velocity block. Conditional on $Q,Y$ under the linkage law, $S=Z-Y^TQ^{-1}Y$ has density proportional to $(\det S)^\kappa$ on positive matrices of prescribed trace. Indeed the determinant weight $\det\mathsf C$ only uses positions. Time reversal and Proposition~\ref{g:gravity} make the normalization block diagonal and the energy fixes just $\tr Z$ given $Q$. By the Gram Jacobian, $S$ thus has the law of a Gram matrix of $N$ independent standard Gaussian columns in $m=k-N-1$ rows scaled to that trace, since $(m-N-1)/2=\kappa$. Its conditional law is orthogonally invariant.

Diagonalize $Y^TQ^{-1}Y$ by a measurable orthogonal choice depending only on $Q,Y$, using any fixed convention in an eigenspace. Take the signs of the off-diagonal entries of $Z$ in this basis. They are the signs of the scalar products of independent uniform vectors on the sphere in $\R^m$. Under the Gaussian comparison $H=G/\sqrt b$, the traceless part of $Z$ is independent of $Q,Y$ and orthogonally invariant. The same signs are then independent fair signs, taking any basis if $Q$ is singular.

Use the signed triangles of \cite{BDER}. Sum the products of the three signs over all triples. Under the Gaussian comparison the mean is zero and the variance $\binom N3$. On the sphere, given two vectors of scalar product $t$, the conditional mean of a triangle containing them is $2|\arcsin t|/\pi$ by the uniform angle in their plane. Its mean is at least $c/\sqrt m$ and its second moment as a conditional mean is $O(1/m)$, by $|t|\le|\arcsin t|\le\pi|t|/2$ and
$\mathbb E t^2=1/m$, $\mathbb E t^4=3/(m(m+2))$ from the beta law and interpolation. Two triangles sharing at most one vertex have zero covariance by rotation invariance. Two sharing an edge are conditionally independent given its vectors. The variance of the sum is therefore $O(N^3+N^4/m)$, negligible compared with its squared mean. Testing at half the mean proves $\delta\to1$. Every sequence has subsequences with the ratio tending to a finite or infinite limit, proving uniformity.
\end{proof}

There is also a way to estimate dimension from a single Liouville observation without knowing the graph or masses. In the \emph{original} Gram matrix take the Schur complement of the vertical and position columns and normalize its diagonal to one. For $N\ge2$ let $R$ be the average squared off-diagonal entry over unordered pairs. Then
\[
 \mathbb E R=1/m,\qquad
 \frac{\operatorname{Var}R}{(\mathbb E R)^2}
 =\frac{2(m-1)}{(m+2)\binom N2}.
\]
Indeed the velocity normalization is diagonal and cancels, so the entries have the spherical representation above. Distinct pairs give uncorrelated squares by conditioning on their common vector if needed. The two moments just computed give the formula. In particular $(N+1+1/R)/k\to1$ in probability as $N\to\infty$ uniformly over all the data.

\subsection*{Angular momentum and the dimension without a field}
Suppose $g=0$. Drop the auxiliary vertical vector and write $F=(X,\dot X)$ in vertex coordinates, $G=F^TF$, $G_E$ for the maximum determinant matrix, $D_0=\log(\det G_E/\det G)$. Use $x_i$ for the position columns. For a chain the change between vertex and rod coordinates multiplies both determinants by the same constant.

\begin{corollary}\label{g:beta}
For the graphs in Theorem~\ref{thm:linkage} without a field and with $N\ge2$, the assertions on the flow, the centre and both dimension thresholds hold for $G,D_0$ starting at $k=2N$, with
\[
 d_0=N(2N+1)-2|\mathcal E|-1,\qquad \kappa_0=(k-2N-1)/2
\]
in place of $d,\kappa$. Write $\mathcal L=\sum_i m_i x_i\wedge\dot x_i$ for the conserved angular momentum. Then
\[
 \|\mathcal L^{\wedge N}/N!\|^2=(\det M)^2\det G .
\]
For $k>2N$ the two deficits in a single Liouville sample satisfy
\[
 D=D_0-\log B,\qquad B\sim\operatorname{Beta}((k-2N)/2,N),
\]
where $B$ is independent of the entire trajectory of $G$ and stays constant in time.
\end{corollary}
\begin{proof}
The exterior product is, up to sign, the wedge of all columns of $F$ multiplied by $\det M$. For $k=2N$ its coefficient is the Pfaffian of the angular momentum matrix. The equations preserve the column span of $F$, by the linear equation for $F$ along each motion. Dropping the vertical removes $2N$ free entries. The Gram change of variables on $k$ rows and $2N$ columns gives density proportional to $\det\mathsf C\,(\det G)^{\kappa_0}$ by the same normal Jacobians. Full rank and finiteness follow as before, also for the one-rod circle at positive energy where the speed is constant. The proofs of Theorems~\ref{g:threshold}, \ref{g:tv} and \ref{g:whole} apply with the same compression since $N^2-1\le d_0\le2N^2+N$, for $N\ge2$. In the last proof use $m=k-N$ since the projected span now has dimension $N$, and $b-\kappa_0=N+1/2$. For one rod $d_0=0$ and $D_0=0$ identically. The wedge and beta identities still hold.

The determinant with a vertical is $\det G$ times the squared norm of the projection of $e$ onto the orthogonal complement of this span. The maximum of that factor is one for every $G$ when $k>2N$. Given $G$, the span is uniform by rotation invariance. Write a uniform unit vector as a normalized standard Gaussian. The squared projected length is the ratio of a chi-square variable with $k-2N$ degrees of freedom to its sum with an independent one with $2N$ degrees of freedom. Its conditional law is independent of $G$, which determines its own trajectory.
\end{proof}

\subsection*{Independent sampling without a field}
For a tree the following gives a second route to the dimension scale, through the cost of generating independent initial conditions. Retain the vertical when forming $\Gamma$.

\begin{theorem}\label{g:sample}
Take $g=0$, $E>0$ and a tree with $N$ moving vertices and $k\ge2$. Propose independent uniform rod directions. Accept with probability
\[
 \sqrt{\frac{\det\mathsf C}{\prod_i\mathsf C_{ii}}}.
\]
At an accepted position project a standard Gaussian for the mass metric orthogonally onto the tangent space and scale it to kinetic energy $E$. The result has normalized Liouville law. For $k\ge N$ the infimum of the mean acceptance probability over all trees and positive data is
\[
 \prod_{j=1}^{N-1}
 \frac{\Gamma((k-j+1)/2)\,\Gamma(k/2)}
 {\Gamma((k-j)/2)\,\Gamma((k+1)/2)}.
\]
For $k<N$ the infimum is zero. For $k\ge 2N+1$ one can sample the full Gram matrix using only matrices of order at most $2N+1$, independent of $k$.
\end{theorem}
\begin{proof}
The incidence change from positions to rods has constant Jacobian. The position delta functions give uniform spherical directions before multiplication by the normal Jacobian $\sqrt{\det\mathsf C}$. The diagonal entries are constant and Hadamard's inequality gives the acceptance bound. The kinetic sphere has constant volume, and the projected Gaussian gives uniform directions in the induced metric. Together these give the shell measure.

After normalization, $\mathsf C$ is the Gram matrix of $u_i\otimes v_i$, where $u_i$ are the independent directions and $v_i$ are the unit vectors along $M^{-1/2}B_i$. In successive orthogonalization the residual length is at least the distance of $u_i$ from the preceding direction span. Indeed the span of the preceding tensors is contained in the tensor product of that direction span with the whole second space. For $j$ preceding directions, $1\le j<k$, the squared distance has conditional law $\operatorname{Beta}((k-j)/2,j/2)$ by the Gaussian projection argument. Multiplying its square-root means gives the bound. For sharpness attach the pivot and every other vertex to a single moving vertex and let its mass tend to zero. All $v_i$ become parallel up to signs. The normalized determinant tends to the direction Gram determinant, zero if $k<N$. Bounded convergence proves sharpness.

Finally generate one vertical, $N$ directions and $N$ initial velocity columns from $2N+1$ independent standard Gaussian columns, normalizing the first $N+1$ and dividing the remaining ones by the square roots of masses. By rotation invariance the first unit column can stand for the fixed vertical. Work in their successive orthonormal frame. With $j$ preceding columns the new projections are independent standard normals and the remaining length is independently chi distributed with $k-j$ degrees of freedom, by orthogonal Gaussian decomposition. The remaining operations preserve the span and use only scalar products.
\end{proof}

For $N\to\infty$ the worst mean acceptance tends to one precisely when $N^2/k\to0$. Indeed the factor with $j$ preceding columns lies between $1-j/k$ and $\sqrt{1-j/k}$ by comparison with the squared distance and Jensen's inequality. These bounds also give bounded worst expected cost in proposals precisely when $N^2/k$ stays bounded along the tail.

\section{Entropy}\label{g:entropy}
For the pendulum fix the data and $E>E_0$. Take the time-one map, with natural logarithms. Write $h_k$ for the metric entropy of normalized Liouville measure.
\begin{maintheorem}\label{g:ent}
Topological entropy is constant for $k\ge2n+1$. There is a bounded measurable $h(t)\ge0$ independent of dimension, with $h(t)=O(\sqrt t)$ at zero, such that
\[
 h_k=\int h(t)\,\PP_{k,E}(D\in dt),\qquad
 h_k=O(k^{-1/2}),\qquad
 \lim_{k\to\infty}-\frac{2}{k}\log h_k
 =\operatorname*{ess\,inf}_{h(t)>0} t .
\]
Here $k\ge2n+1$, with the empty infimum and $-\log 0$ taken as infinity. Thus metric entropy is positive in one such dimension if and only if it is positive in every such dimension.
\end{maintheorem}
\begin{proof}
Each fibre of the Gram projection is a compact orthogonal group orbit. Two representatives differing by nearby rotations stay uniformly near each other for all times because the flow is equivariant and the full energy surface compact. A finite net of rotations therefore covers the fibre for every orbit length at fixed accuracy. Its fibre entropy is zero. The relative variational principle \cite{LW} gives equality of metric entropies under projection for every invariant probability, and Bowen's inequality \cite{B} gives equality of topological entropies. The reduced compact system stabilizes by Theorem~\ref{thm:oneflow}.

Disintegrate the reduced measure over the invariant $D$. Formula \eqref{eq:gibbs} gives the same conditional probabilities in all the stated dimensions, up to common null sets. Their entropies give $h(t)$ by the ergodic decomposition formula \cite{Wal}. The time-one map on the compact body is smooth with bounded derivative, because $X\circ J$ is uniformly positive definite. Write $L$ for its derivative at the centre in affine coordinates. Invariance of $D$ makes $L$ orthogonal in the positive Hessian metric there. In that fixed norm the map on the convex sublevel $D\le t$ is Lipschitz with constant $1+O(\sqrt t)$ by Taylor's theorem. A mesh of size $\epsilon\,\mathrm{Lip}^{-j}$ spans $j$ iterates up to $\epsilon$, so the entropy there is at most $d\log\max(1,\mathrm{Lip})$, $d=\dim\body$. The same estimate globally gives boundedness. This proves the asserted local bound and the estimate on $h_k$ by the gamma mean.

Relative to the law at $k_0=2n+2$, integration amounts to tilting by $\exp(-(k-k_0)t/2)$ and normalizing. For a finite positive measure the logarithmic decay of its Laplace transform divided by the parameter is the infimum of its support, by restricting to any interval just above the infimum and bounding the whole integral from above. Apply this to the law and to the law multiplied by $h$. The denominator has infimum zero. All positive regular levels have positive density by radial inversion.
\end{proof}

For $g=0$ and $n\ge2$ the entropy theorem also holds starting at $k=2n$ with $D_0$ and its own conditional entropy function. Indeed use the $O(k)$ fibres of $G$, the density of Corollary~\ref{g:beta} and the same Hessian argument, taking $k_0=2n+1$.

\section{A question}
\begin{question}
For two equal rods and masses in nonzero gravity, at which energies does the common conditional entropy $h(t)$ have positive integral over a set of levels of positive measure?
\end{question}

\end{document}